\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{booktabs,enumitem,needspace}
\usepackage[width=154mm,height=242mm,headheight=15pt,headsep=6mm,footskip=10mm]{geometry}
\usepackage{fancyhdr,xcolor}
\usepackage[unicode,hypertexnames=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\definecolor{ink}{RGB}{29,65,87}
\hypersetup{pdfauthor={Zhou Longfei},pdftitle={Minimum-Volume Projections of the Cross-Polytope and an Exact Local Stability Profile},pdfsubject={Orthogonal projections and sharp stability},pdfkeywords={cross-polytope, projection volume, stability, Rademacher sums},colorlinks=true,allcolors=ink}
\setlist{nosep,leftmargin=1.8em,topsep=5pt,itemsep=3pt}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\row}{\operatorname{row}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\cM}{\mathcal M}
\newcommand{\cA}{\mathcal A}
\newcommand{\cR}{\mathcal R}
\newcommand{\cT}{\mathcal T}
\newcommand{\cV}{\mathcal V}
\newcommand{\cE}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1.}\quad}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Minimum-Volume Projections of the Cross-Polytope\\[3pt]and an Exact Local Stability Profile\par}
\medskip
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
{\large Zhou Longfei\footnote{\href{mailto:longfei.gabriel.zhou@gmail.com}{\texttt{longfei.gabriel.zhou@gmail.com}}}\par}
\end{center}
\begin{abstract}
Let $V(H)$ be the $k$-dimensional volume of the orthogonal projection of the unit ball of $\ell_1^n$ onto $H$, with $1\le k<n$. At any signed coordinate-block plane $H_0$, we determine the least value of $V(H)/V(H_0)$ at every sufficiently small prescribed distance $r=\|P_H-P_{H_0}\|_F$. It is
\[
 \sqrt{1-r^2/2}+\frac{r}{\sqrt{2C}},
\]
where $C$ is explicit in the block sizes. We give a sufficient radius, classify all attaining planes, and determine the exact distance to the extremal directions at small tangent loss. For balanced blocks this gives the sharp local profile at the set of global minimizers. The proof identifies the first variation as a sum of expected maxima of Rademacher sums and bounds the higher-order volume error by the norm of the second minors of the perturbation. The latter bound controls directions converging to a rank-one extremizer as the radius tends to zero.
\end{abstract}
\begingroup\small
\noindent\textbf{Keywords.} Cross-polytope, orthogonal projection, sharp stability, Rademacher sums.\\
\textbf{Mathematics Subject Classification (2020).} 52A40, 52A38, 52B11.
\endgroup

\section{Introduction and main results}\label{sec:intro}
Let $B_1^n=\conv\{\pm e_i:1\le i\le n\}$. For $H,E$ in the real Grassmannian $\Gr(k,n)$, write
\[
 V(H)=\vol_k(P_HB_1^n),\qquad d(H,E)=\|P_H-P_E\|_F.
\]
Here $P_H$ denotes the orthogonal projector, $\vol_k$ is intrinsic Euclidean volume, and the Frobenius distance has no factor $1/\sqrt2$. How large a volume increase is forced by moving the projection plane a prescribed distance from a minimizer? We answer this question in a neighborhood of the minimizing family, including all equality cases at positive distance.

\subsection{The minimum and the sharp local profile}
A signed partition $\cA$ consists of nonempty blocks $A_1,\ldots,A_k$ partitioning $[n]$ and signs $\sigma_a\in\{-1,1\}$ for $a\in[n]$. Put $m_i=|A_i|$ and
\[
 H_{\cA}=\operatorname{span}\left\{m_i^{-1/2}\sum_{a\in A_i}\sigma_a e_a:1\le i\le k\right\}.
\]
Write $n=qk+b$, $0\le b<k$. A partition is balanced if its sizes differ by at most one. The corresponding planes form a finite set $\cM$. Define
\[
 W=q^{(k-b)/2}(q+1)^{b/2},\qquad
 V_*=\frac{2^k}{k!\,W},\qquad d_*(H)=\min_{E\in\cM}d(H,E).
\]
We recall the global theorem with its dependencies made explicit in Section~\ref{sec:global}.

\begin{thm}[Minimum and equality, following Ky and the symmetric Mahler inequality]\label{th:minimum}
For $1\le k\le n$, one has $V(H)\ge V_*$, with equality precisely for the planes $H\in\cM$.
\end{thm}

\noindent
For $C>0$ define the profile function
\[
 \Phi_C(r)=\sqrt{1-r^2/2}+\frac{r}{\sqrt{2C}}\qquad(0\le r<\sqrt2).
\]
\begin{thm}[Sharp stability at the minimum]\label{th:balanced}
Suppose $1\le k<n$. Put
\begin{equation}\label{eq:Cstar}
 C_*=\begin{cases}
 n-1 & k=1,\\
 2(q-1) & k\ge2,\ b=0,\\
 2q+1 & k\ge2,\ b>0,\ q\ge2,\\
 3 & k\ge2,\ q=1,\ 2k-n=1,\\
 4 & k\ge2,\ q=1,\ 2k-n\ge2.
 \end{cases}
\end{equation}
There exists $r_{n,k}>0$ such that for every $0\le r<r_{n,k}$,
\begin{equation}\label{eq:main}
 \boxed{\displaystyle\min_{d_*(H)=r}\frac{V(H)}{V_*}=\Phi_{C_*}(r).}
\end{equation}
The nearest minimizing plane is unique in this range. All equality cases at $r>0$ are given by Theorem~\ref{th:local} at that plane. In particular,
\begin{equation}\label{eq:balancedlim}
 \limsup_{\substack{\eta(H)\downarrow0\\ \eta(H)>0}}
 \frac{d_*(H)}{\eta(H)}=\sqrt{2C_*},\qquad
 \eta(H)=\log\frac{V(H)}{V_*}.
\end{equation}
\end{thm}

The coefficient of $r^2$ in $\Phi_C(r)$ is $-1/4$. Thus the optimal limiting ratio in \eqref{eq:balancedlim} need not be a valid upper bound on the ratio throughout a neighborhood. Equation~\eqref{eq:main} resolves the finite-distance question.

\subsection{Arbitrary block sizes and equality directions}
Order the block sizes so that $M=m_1\ge\cdots\ge m_k=s$. If $k\ge2$, write $w_{(1)}\ge w_{(2)}$ for the largest two entries of the list $(1/m_i)_{i=1}^k$, with multiplicity. Assume $k<n$ and define
\begin{equation}\label{eq:C}
 C=C_{\cA}=\begin{cases}
 n-1 & k=1,\\
 2(w_{(1)}+w_{(2)}) & k\ge2,\ M=2,\\
 (M-1)(1+M/s) & k\ge2,\ M\ge3 .
 \end{cases}
\end{equation}

By a diagonal orthogonal change of signs we can suppose all $\sigma_a=1$. All descriptions of planes in these coordinates are to be transformed back by the same sign change. Label a column by $(i,a)$, with $1\le a\le m_i$, and let $Y_0$ have column $e_i\in\R^k$ at that label. For a $k\times n$ matrix $Z$ with columns $z_{ia}$ set
\[
 \cT=\{Z:ZY_0^\top=0\}
 =\{Z:\textstyle\sum_a z_{ia}=0\ \text{for each }i\},
 \qquad H(Z)=\row(Y_0+Z).
\]
The following finite set $\cR\subset\cT$ describes the equality cases. Each matrix has only one nonzero block $i$ of size $M$. Permute its columns arbitrarily in the following list.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $k=1$, take $n-1$ copies of $1$ and one copy of $-(n-1)$.
\item If $k\ge2$ and $M=2$, take $u,-u$ where $u=\pm e_p\pm e_j$ with independent signs, $p\ne j$ and $1/m_p+1/m_j=w_{(1)}+w_{(2)}$.
\item If $k\ge2$ and $M\ge3$, take $M-1$ copies of $u=e_i\pm e_j$ and one copy of $-(M-1)u$, where $j\ne i$ and $m_j=s$.
\end{enumerate}
In case (ii) the two coordinates may both be transverse to the source axis $e_i$. In case (iii) the sign of the axial coordinate in the repeated column is fixed.

\begin{thm}[Local profile and rigidity]\label{th:local}
For any signed partition with $1\le k<n$, put $H_0=H_{\cA}$ and $V_0=2^k/(k!\sqrt{\prod_i m_i})$. For $0\le r<r_{\cA}$, with a positive sufficient radius given in \eqref{eq:radius},
\begin{equation}\label{eq:profile}
 \min_{d(H,H_0)=r}\frac{V(H)}{V_0}=\Phi_C(r).
\end{equation}
At $r>0$ the minimizers are exactly
\begin{equation}\label{eq:parameter}
 H(tR),\qquad R\in\cR,\qquad t=\frac{r}{\sqrt{C(2-r^2)}}.
\end{equation}
Every $H_0$ is a strict local minimum. The sharp limiting ratio at $H_0$ equals $\sqrt{2C}$. More precisely, for any sequence $H(Z)\to H_0$, $Z\ne0$,
\begin{equation}\label{eq:rays}
 \frac{d(H(Z),H_0)}{\log(V(H(Z))/V_0)}\longrightarrow\sqrt{2C}
 \quad\Longleftrightarrow\quad
 \dist_m\bigl(Z/G(Z),\cR\bigr)\longrightarrow0 ,
\end{equation}
where $G$ and $\|\cdot\|_m$ are defined in \eqref{eq:G} and \eqref{eq:metric}.
\end{thm}
Theorem~\ref{th:omega} below gives the exact distance to $\cR$ under a small loss in squared tangent speed, in both the weighted and ordinary Frobenius norms. Estimate~\eqref{eq:rigid} controls that distance using the actual volume gap above the profile.

\subsection{Previous work and proof strategy}
Ivanov \cite[Conjecture 1.4 and Theorem 1.5]{iv} formulated the minimum problem and proved the planar case. See Nayar and Tkocz \cite[Section 3.3]{nt} for related projection problems. Ky \cite[Corollary 7.6]{ky} gave the deduction of Theorem~\ref{th:minimum}, including equality and a linear stability estimate, under the symmetric volume-product inequality for the relevant sections. The general bound in \cite{mahler} supplies this input. We include the deduction to specify precisely what is used from the global theory.

In codimension one, Cauchy's formula relates the problem to the sharp $L^1$ Khintchine inequality of Szarek \cite{sz}. De, Diakonikolas and Servedio \cite{dds} proved a robust form. Fang and Wang \cite[Theorem 1]{fw} obtained an exact four-coordinate profile, and Xie \cite{xie} determined the best global linear constant in the normal-vector metric. For $k=n-1$, $n\ge4$, the profile \eqref{eq:main} already follows on $0\le r\le1$ from \cite{fw}. We give the conversion in Section~\ref{sec:examples}. The main range of interest here is $2\le k\le n-2$.

We use the block coordinates and projector identities of the simplex analysis in \cite[Sections 9--11]{zhou}. The absence of an affine constraint changes the first variation. In place of the simplex facet gauges one obtains maxima of sign sums. The corresponding section calculation in \cite[Theorem 6.1]{ky} uses continuous uniform variables. The sign law here results from taking the cone measure of the facets of $B_1^k$. The sharp weighted inequality and its exceptional equality cases are proved in Section~\ref{sec:sign}.

There is a further distinction between evaluating the volume on the extremal rays, as in \cite[equation (29)]{zhou}, and minimizing it over a whole distance sphere. A uniform quadratic error in the first variation alone allows competing directions to approach a sharp ray at the same rate as the radius. We control the error by second minors. These vanish on every sharp ray and are bounded linearly by the tangent loss on the normalized boundary. This yields \eqref{eq:profile} at positive radii. The local proof uses neither of the two external inequalities in Theorem~\ref{th:minimum}.

\section{The global minimum and all equality cases}\label{sec:global}
\begin{proof}[Proof of Theorem~\ref{th:minimum}]
Let $S=H\cap[-1/2,1/2]^n$. The polar is taken in $H$. For $x\in H$ the support function of $2P_HB_1^n$ at $x$ is $2\|x\|_\infty$, so the bipolar theorem gives $S^\circ=2P_HB_1^n$. In particular $|S^\circ|=2^kV(H)$, with $|\cdot|$ denoting intrinsic $k$-volume. We have the exact identity
\begin{equation}\label{eq:split}
 \log\frac{V(H)}{V_*}
 =\log\frac{k!\,|S|\,|S^\circ|}{4^k}
  +\log\frac{W}{|S|}.
\end{equation}
The first summand is nonnegative by the symmetric Mahler inequality \cite[Theorem 1.1]{mahler}, since $S$ is an origin-symmetric convex body with interior in $H$. The second is nonnegative by Ky's section theorem \cite[Theorem 1.1]{ky}. Vanishing of the sum forces $|S|=W$, which characterizes the signed balanced planes by that section theorem.

For any signed block plane, the nonzero images of the signed coordinate vectors in its orthonormal block basis are copies of $\pm e_i/\sqrt{m_i}$. Hence
\begin{equation}\label{eq:blockvol}
 V(H_{\cA})=\frac{\vol_k(B_1^k)}{\sqrt{\prod_i m_i}}
          =\frac{2^k}{k!\sqrt{\prod_i m_i}},
\end{equation}
by splitting into orthant simplices. For balanced blocks this is $V_*$. Thus no volume-product equality theorem is needed. If $k=n$, the unique plane is $\R^n$ and the same formula holds.
\end{proof}

\section{Analytic coordinates and the volume correction}\label{sec:chart}
Fix $k<n$ and a signed partition. Use the coordinates of Section~\ref{sec:intro} after undoing signs. In these coordinates $H_0=\row(Y_0)$. Define
\begin{equation}\label{eq:metric}
 D=\diag(m_1,\ldots,m_k),\quad
 \langle X,Z\rangle_m=\tr(X^\top D^{-1}Z),\quad
 \|Z\|_m=\|D^{-1/2}Z\|_F .
\end{equation}
Write $Y=Y_0+Z$, $y_{ia}=e_i+z_{ia}$, and
\[
 S_Z=D^{-1/2}ZZ^\top D^{-1/2},\quad
 K_Z=\conv\{\pm y_{ia}\}_{i,a},\quad L(Z)=\frac{|K_Z|}{|B_1^k|}.
\]
In particular $B_1^k\subset K_Z$ by the block means. Let $\eta_0(H)=\log(V(H)/V_0)$ with $V_0=V(H_0)$.

\begin{lem}[Block chart]\label{lem:chart}
The space $\cT$ has dimension $d_0=k(n-k)$. The map $Z\mapsto H(Z)$ is a real analytic chart in projector coordinates onto precisely the planes for which $T_H=Y_0P_HY_0^\top D^{-1}$ is invertible. The inverse and the two metric identities are
\begin{align}
 Z&=T_H^{-1}Y_0P_H-Y_0,\label{eq:inverse}\\
 h^2:=\tfrac12d(H,H_0)^2&=\tr\big[S_Z(I+S_Z)^{-1}\big],\label{eq:h}\\
 \eta_0(H)&=\log L(Z)-\tfrac12\log\det(I+S_Z).\label{eq:log}
\end{align}
The chart contains every $H$ with $d(H,H_0)<1$. For $h<1$ in the chart,
\begin{equation}\label{eq:normcomp}
 h^2\le\|Z\|_m^2\le \frac{h^2}{1-h^2}.
\end{equation}
\end{lem}

\begin{proof}
In each block all columns except the last are free. The remaining column is minus their sum. The lifted simplex chart of \cite[Section 9]{zhou} imposes another linear constraint. Here the entries within a column are unrestricted. We have $YY_0^\top=D$ and $YY^\top=D+ZZ^\top$, so $Y$ has full row rank. For $H=H(Z)$,
\[
 P_H=Y^\top(YY^\top)^{-1}Y,\qquad
 T_H=D(YY^\top)^{-1},\qquad Y_0P_H=T_HY .
\]
This proves \eqref{eq:inverse}. Conversely, whenever $T_H$ is invertible, $Y=T_H^{-1}Y_0P_H$ has its rows in $H$ and $YY_0^\top=D$. Thus $Y$ spans $H$ and $Z=Y-Y_0$ belongs to $\cT$. Both maps are rational in their respective matrix coordinates on these open domains. If $T_H$ is singular, the Gram matrix of the projected block indicators is singular, so $H_0$ contains a unit vector annihilated by $P_H$. This implies $d(H,H_0)\ge1$.

Since $P_{H_0}=Y_0^\top D^{-1}Y_0$,
\[
 \tr(P_HP_{H_0})=\tr\big((YY^\top)^{-1}D\big)=\tr(I+S_Z)^{-1}.
\]
Subtracting from $k$ gives \eqref{eq:h}. The rows of $(YY^\top)^{-1/2}Y$ are orthonormal. In the resulting coordinates the projected body is $(YY^\top)^{-1/2}K_Z$. Taking determinants and using \eqref{eq:blockvol} proves \eqref{eq:log}. For $T=\tr S_Z=\|Z\|_m^2$, summing $\lambda/(1+\lambda)$ over the eigenvalues yields $T/(1+T)\le h^2\le T$. This implies \eqref{eq:normcomp}.
\end{proof}

The correction in \eqref{eq:log} has no linear term. For later use we record two uniform bounds, obtained from $0\le x-\log(1+x)\le x^2/2$ and $0\le x-x/(1+x)\le x^2$ for $x\ge0$:
\begin{equation}\label{eq:tracebounds}
 0\le T-\log\det(I+S_Z)\le T^2/2,\qquad
 0\le T-h^2\le T^2 .
\end{equation}

\section{First variation of the centrally symmetric hull}\label{sec:variation}
Let $\eps=(\eps_1,\ldots,\eps_k)$ be uniform on $\{-1,1\}^k$. All expectations involving these signs are finite averages. Set
\begin{equation}\label{eq:G}
 \begin{aligned}
 G(Z)&=\sum_{i=1}^k g_i(Z),\\
 g_i(Z)&=\E\max_{1\le a\le m_i}\eps_i\langle\eps,z_{ia}\rangle
 =\E\max_a\left(z_{ia,i}+\sum_{j\ne i}\eps_j z_{ia,j}\right).
 \end{aligned}
\end{equation}
The second expression uses the independence of $(\eps_i\eps_j)_{j\ne i}$. The index after the comma denotes a coordinate in $\R^k$.

\begin{lem}[Sign formula]\label{lem:first}
For every $Z\in\cT$ one has
\begin{equation}\label{eq:directional}
 \lim_{u\downarrow0}\frac{L(uZ)-1}{u}=G(Z).
\end{equation}
The gauge $G$ is continuous, sublinear and strictly positive away from zero. The set $K=\{Z\in\cT:G(Z)\le1\}$ is a compact polytope with zero in its relative interior. Moreover
\begin{equation}\label{eq:tg}
 G(Z)\le\sqrt{kM}\,\|Z\|_m .
\end{equation}
\end{lem}
\begin{proof}
For $k=1$ the positive endpoint for small $u$ is $1+u\max_a z_{1a}$, which proves \eqref{eq:directional}. Suppose $k\ge2$. Take a point $x=(\eps_i p_i)_i$ in the relative interior of an old facet, with $p_i>0$ and $\sum_i p_i=1$. Write $\rho_u(x)=\max\{\lambda\ge0:\lambda x\in K_{uZ}\}$ and $b_i=\max_a\eps_i\langle\eps,z_{ia}\rangle$.

\head{Upper radial bound}
The vector $\xi(u)$ with coordinates $\eps_i(1-u b_i)$ satisfies
\[
 \langle \xi(u),\eps_i(e_i+uz_{ia})\rangle
 =1+u(\eps_i\langle\eps,z_{ia}\rangle-b_i)+O_Z(u^2)
 \le1+O_Z(u^2).
\]
At the opposite vertices the value tends to $-1$. Thus $\rho_u(x)(1-u\sum_i p_i b_i)\le 1+O_Z(u^2)$.

\head{Lower radial bound}
For each $i$ select a label $a_i$ attaining $b_i$. Let $B(u)$ have columns $\eps_i(e_i+uz_{ia_i})$, and let $E=\diag(\eps_i)$. Then $B(0)=E$, $Ex=p$, and
\[
 B(u)^{-1}x=p-u E B'(0)p+O_Z(u^2),\qquad
 \one^\top B(u)^{-1}x=1-u\sum_i p_i b_i+O_Z(u^2).
\]
For fixed interior $p$ the coefficients are positive when $u$ is sufficiently small. The simplex with vertices zero and these selected columns is contained in $K_{uZ}$. Its radial factor is the reciprocal of the last sum. Together the bounds give $\rho_u(x)=1+u\sum_i p_i b_i+O_Z(u^2)$ for each such $x$.

\head{Integration}
The inclusion
\[
 B_1^k\subset K_{uZ}\subset (1+u\max_{i,a}\|z_{ia}\|_1)B_1^k
\]
dominates $(\rho_u^k-1)/u$ uniformly for $0<u\le1$. Cone measure chooses the orthant uniformly and $p$ uniformly on its simplex. Indeed, the substitution $x_i=\eps_i v p_i$, with $p_k=1-\sum_{i<k}p_i$, has absolute Jacobian $v^{k-1}$ in each orthant. Integrating in $v$ gives $L(uZ)=\E_{\eps,p}\rho_u^k$. The facet boundaries have zero cone measure. Dominated convergence and $\E p_i=1/k$ prove \eqref{eq:directional}. This argument permits the chosen labels to change from facet to facet.

\head{The gauge}
Centering makes every maximum in \eqref{eq:G} nonnegative. If $g_i=0$, all forms in that block vanish for every sign pattern because their sum is zero. The signs span $\R^k$, so the block vanishes. The sum of finite maxima of linear functions is the maximum of finitely many linear functions, which proves the polyhedral assertion by compactness of the unit sphere in $\cT$. Finally, Cauchy--Schwarz and sign orthogonality give
\[
 g_i^2\le\E\sum_a\langle\eps,z_{ia}\rangle^2=\sum_a\|z_{ia}\|_2^2.
\]
Sum over the blocks and use $\|Z\|_F^2\le M\|Z\|_m^2$ to get \eqref{eq:tg}.
\end{proof}

\section{The sharp weighted inequality for sign maxima}\label{sec:sign}
\begin{prop}\label{prop:sharp}
Every $Z\in\cT$ satisfies
\begin{equation}\label{eq:sharp}
 \boxed{\ \|Z\|_m^2\le C\,G(Z)^2.\ }
\end{equation}
On $G(Z)=1$ equality holds exactly for $Z\in\cR$. In particular every maximizing direction has rank one.
\end{prop}

\begin{proof}
For a fixed block $i$ write $A_i=\sum_{a,j}z_{ia,j}^2/m_j$, so $\sum_i A_i=\|Z\|_m^2$. We first give the scalar estimate used on individual pairs of labels.

\head{The scalar inequality}
For $B=\sum_j c_j\eps_j$ we use Szarek's inequality~\cite{sz}
\begin{equation}\label{eq:sign}
 \E|B|\ge\|c\|_2/\sqrt2 .
\end{equation}
For $c\ne0$, equality holds precisely for two nonzero coefficients of equal magnitude. We recall the Fourier argument presented in \cite[Section 3.1]{dds} and give the rigidity step. Write $f=|B|$ and $\partial_j f=(f(\eps)-f(\eps^{(j)}))/2$, where $\eps^{(j)}$ flips sign $j$. Only even degrees occur in the Walsh expansion. Each nonconstant squared Fourier coefficient is counted at least twice in the derivative sum, so
\[
 2\operatorname{Var} f\le\sum_j\E(\partial_j f)^2\le\sum_j c_j^2=\E f^2.
\]
Indeed $\partial_j$ keeps precisely the Walsh characters involving $j$. The second inequality follows from $|\partial_j f|\le |c_j|$ by the reverse triangle inequality. These inequalities imply $(\E f)^2\ge \E f^2/2$. Equality forces equality in both estimates, so the only possible degrees are zero and two. Hence $\sum_j\partial_j f=2(f-\E f)$. Also, $B$ cannot change strictly from positive to negative across an edge, since that would give strict reverse triangle inequality. At $B\ne0$ this gives $\partial_j f=\operatorname{sgn}(B)c_j\eps_j$, so summing gives $2(f-\E f)=f$ there. Every nonzero absolute sum is therefore the maximum $\|c\|_1$. A single coefficient gives strict inequality. With at least two, flipping any active sign at the maximum must give zero. Every active magnitude is consequently $\|c\|_1/2$, as claimed. The converse follows by averaging over the four choices of signs. In particular, a nonzero extremal form vanishes with probability $1/2$ and has constant absolute value off its zero set.

\head{Small blocks}
For $k=1$ put $g=\max_a z_{1a}$ and $y_a=g-z_{1a}$. Then $y_a\ge0$, $\sum y_a=ng$ and $\sum z_{1a}^2=\sum y_a^2-ng^2\le n(n-1)g^2$. Equality concentrates $y$ at one label. Now take $k\ge2$. A singleton block vanishes. For a block of size two write its columns as $u,-u$. Then $g_i=\E|\langle u,\eps\rangle|$, so $g_i\ge\|u\|_\infty$ by conditioning, and $\|u\|_2^2\le2g_i^2$. The block energy $A_i$ satisfies
\[
 A_i=2\sum_j u_j^2/m_j
 \le 2w_{(2)}\|u\|_2^2+2(w_{(1)}-w_{(2)})\|u\|_\infty^2
 \le 2(w_{(1)}+w_{(2)})g_i^2.
\]
Since $w_{(2)}>0$, equality requires equality in \eqref{eq:sign} and precisely the weight condition in the proposition. If $M\ge3$, the coefficient is at most $4/s<C$. If $M=2$, summing the bounds gives \eqref{eq:sharp} since $\sum_i g_i^2\le(\sum_i g_i)^2$, with equality for $G=1$ only when one block is active.

\head{Blocks of size at least three}
Fix $m=m_i\ge3$ and write $v_j=(z_{ib,j})_{b=1}^m$. Each $v_j$ has zero sum. Put $a=v_i$, $U=\sum_{j\ne i}\eps_j v_j$, $L_b=a_b+U_b$, $T=\max_b L_b$, and $g=\E T$. We have $y_b=g-a_b\ge0$ and $\sum_b y_b=mg$. For each pair $b<c$, the inequality $\E\max(L_b,L_c)\le g$ gives
\[
 \E|L_b-L_c|\le y_b+y_c .
\]
In this absolute value the constant term $a_b-a_c$ may be multiplied by an independent sign without changing the distribution, by symmetry of the random part. Applying \eqref{eq:sign} to the resulting linear form yields
\[
 \sum_{j\ne i}(v_{j,b}-v_{j,c})^2
 \le 2(y_b+y_c)^2-(y_b-y_c)^2=y_b^2+y_c^2+6y_by_c.
\]
Using $\sum_{b<c}(v_b-v_c)^2=m\|v\|_2^2$ for a centered vector $v$ and $2\sum_{b<c}y_by_c=m^2g^2-\sum_b y_b^2$ gives
\begin{equation}\label{eq:pairs}
 m\sum_{j\ne i}\|v_j\|_2^2\le(m-4)\sum_b y_b^2+3m^2 g^2,\qquad
 \|v_i\|_2^2=\sum_b y_b^2-mg^2 .
\end{equation}
Thus the energy of the block is bounded by
\begin{align}
 A_i=\sum_j\|v_j\|_2^2/m_j
 &\le \frac{m+s-4}{ms}\sum_b y_b^2+\left(\frac{3m}{s}-1\right)g^2\nonumber\\
 &\le(m-1)(1+m/s)g^2.\label{eq:block}
\end{align}
Here $m+s\ge4$ and $\sum y_b^2\le m^2g^2$. The last coefficient in \eqref{eq:block} increases strictly with $m$. Summing the block bounds gives $\sum_i A_i\le C\sum_i g_i^2\le CG^2$. At equality with $G=1$, only one block can be active since the $g_i$ are nonnegative and only zero blocks have $g_i=0$. This block has size $M$. The cases $k=1$ and $M=2$ are now settled.

\head{Rigidity when the coefficient vanishes}
Normalize the active block by $g=1$. If $m+s>4$, equality in \eqref{eq:block} forces $y$ to be supported at one label. We prove the same assertion when $(m,s)=(3,1)$. Equality in \eqref{eq:pairs} forces equality for every pair, so each pair maximum equals $T$ pointwise. The zero-sum triple is either zero or a permutation of $(T,T,-2T)$ with $T>0$. Let $E_b$ be the event that $b$ is the unique negative entry. Then $y_b=3\E[T\mathbf1_{E_b}]$.

Whenever $y_b+y_c>0$, the pair attains equality in \eqref{eq:sign}. Hence $|L_b-L_c|=3T\mathbf1_{E_b\cup E_c}$ is nonzero with probability $1/2$ and has constant amplitude there. Call an event active if it has positive probability. Exactly two active events are impossible. Pairing each with the missing index would give probability $1/2$ to each active event, whereas their disjoint union would also have probability $1/2$. With three active events the three pairwise sums of probabilities equal $1/2$, so each probability is $1/4$. The three pairwise amplitude conditions on their overlapping unions force $T$ to be constant wherever it is positive. Then the $y_b$ are equal, $a=0$, and symmetry of $U$ would also produce a nonzero triple with a unique maximum. This contradicts the pair condition. Exactly one event is active.

\head{Completing the rigidity argument}
For every $m\ge3$ we have shown that $y$ is concentrated at one label. The other $m-1$ entries $L_b$ have expectation $1$ and are bounded above by $T$, which has the same expectation. Hence all equal $T$ pointwise. Uniqueness of the coefficients of a sign polynomial shows that their common form is $1+\langle u,\eps\rangle$ with $u_i=0$. The remaining entry is $-(m-1)T$ by centering. Since $T\ge0$, we have $\|u\|_1\le1$. Thus
\[
 A_i=m(m-1)\left(\frac1m+\sum_{j\ne i}\frac{u_j^2}{m_j}\right),
 \qquad
 \sum_{j\ne i}\frac{u_j^2}{m_j}\le\frac{\|u\|_2^2}{s}
 \le\frac{\|u\|_1^2}{s}\le\frac1s .
\]
Equality requires one coordinate of magnitude one at a smallest other block. This gives case (iii) of the list. Conversely, direct substitution in each of (i)--(iii) gives $G=1$ and energy $C$.
\end{proof}

\section{Uniform control by second minors}\label{sec:minor}
For a matrix $Z$ let $J_2(Z)$ be the Euclidean norm of all its two-by-two minors, with value zero if there are none. This is the Frobenius norm of $\bigwedge^2 Z$. The following bound remains useful even as $Z$ approaches a matrix of rank one. We give explicit, deliberately conservative constants. Write
\begin{equation}\label{eq:polyconstants}
 p=2^k,\quad N=p\binom nk,\quad A_0=\sqrt{kMC},\quad
 \tau_0=\frac1{4kA_0(N+p)},\qquad B=\frac{2Nk^2\,3^N}{p}.
\end{equation}

\begin{lem}[A uniform remainder]\label{lem:minor}
For $G(X)=1$ and $0\le t\le\tau_0$,
\begin{equation}\label{eq:minor}
 |L(tX)-1-t|\le B t^2 J_2(X).
\end{equation}
In particular $L(tX)=1+t$ on every normalized rank-one direction in this interval.
\end{lem}

\begin{proof}
\head{A finite family of polynomials}
The origin lies in the interior of every $K_Z$. Triangulate the boundary using only its vertices, for instance by a pulling triangulation with a fixed vertex order, and cone each simplex to zero. One may obtain this triangulation by recursively coning from the first vertex of a face to the triangulated facets of that face not containing it. Restrictions agree on common faces by the same recursion. At coincident vertices choose a single label. A boundary simplex cannot contain a point and its negative. There are at most $N$ choices of $k$ distinct column labels and signs. Since $|B_1^k|=p/k!$, the normalized volume equals one of at most $3^N$ polynomials
\[
 P(Z)=p^{-1}\sum_{I}\xi_I\det Y_I,\qquad \xi_I\in\{-1,0,1\},
\]
where $Y_I$ has the selected signed columns in a fixed order. A simplex occurs at most once. The choices of $\xi_I$ may depend on $Z$. Volume varies continuously, since the hulls vary continuously in Hausdorff distance and all contain $B_1^k$.

\head{Constant terms}
By \eqref{eq:sharp}, $\|X\|_F\le\sqrt{MC}$ and each perturbation column has $\ell_1$ norm at most $A_0$. The hull inclusion in Lemma~\ref{lem:first} and multilinearity of determinants give
\[
 0\le L(tX)-1\le (1+tA_0)^k-1,\qquad
 |P(tX)-P(0)|\le\frac{N}{p}\big[(1+tA_0)^k-1\big].
\]
For $0\le t\le\tau_0$ the bracket is at most $2k t A_0$, by $(1+x)^k\le e^{kx}$. If $L(tX)=P(tX)$, then $|P(0)-1|\le1/(2p)$. All $P(0)$ belong to $p^{-1}\mathbb Z$, so every active polynomial has constant term one.

\head{Higher terms}
Write $P(tX)=1+t\ell_P(X)+R_P(tX)$ for the remaining polynomials. In a degree-$j$ determinant term with $j\ge2$, the area of the parallelogram of any two selected perturbation columns is at most $J_2(X)$ by the two-column Gram formula. Bounding the remaining lengths by $A_0$ for perturbation columns and by one for old columns gives
\[
 |R_P(tX)|\le\frac Np J_2(X)\sum_{j=2}^k\binom{k}{j}t^j A_0^{j-2}
 \le\frac{Nk^2}{p}\,t^2 J_2(X).
\]
Indeed the sum for $k\ge2$ is at most $\binom{k}{2}t^2(1+tA_0)^{k-2}$. For $k=1$ it is empty.

\head{Changes of triangulation}
Fix $t>0$. On $0<u\le t$ the function $(L(uX)-1)/u$ is continuous and extends at zero with value $1$ by Lemma~\ref{lem:first}. Its image lies in the union of closed intervals centered at $\ell_P(X)$ with common radius $(Nk^2/p)t J_2(X)$. This contains the endpoint at zero as well, by finiteness. The image is connected, hence its diameter is at most the sum of these interval lengths. Comparing the values at $0$ and $t$ and multiplying by $t$ proves \eqref{eq:minor}.
\end{proof}

\begin{cor}[First-order speeds]\label{cor:speed}
Uniformly as $Z\to0$, writing $t=G(Z)$,
\begin{equation}\label{eq:exp}
 \eta_0(H(Z))=t+O_{\cA}(t^2),\qquad
 h^2=\|Z\|_m^2+O_{\cA}(t^4).
\end{equation}
If $Z(u)=uX+o(u)$ as $u\downarrow0$, with $Z(0)=0$, then
\begin{equation}\label{eq:speed}
 \left.\frac{d}{du}\right|_{0+}\log V(H(Z(u)))=G(X),\qquad
 \frac12\left\|\left.\frac{d}{du}\right|_{0+}P_{H(Z(u))}\right\|_F^2
 =\|X\|_m^2 .
\end{equation}
\end{cor}
\begin{proof}
For $t>0$ set $X'=Z/t$. The gauge sphere is compact, so $J_2(X')$ is bounded. Use \eqref{eq:minor}, \eqref{eq:log}, \eqref{eq:tracebounds} and $\|Z\|_m^2\le Ct^2$. Positive homogeneity and continuity give $G(Z(u))=uG(X)+o(u)$. Analyticity of the projector in the chart now gives \eqref{eq:speed}.
\end{proof}

\section{Distance to the maximizing directions}\label{sec:loss}
For $G(X)=1$ define
\[
 \Delta(X)=C-\|X\|_m^2,\qquad
 \omega_\nu(\eps)=\max_{\substack{G(X)=1\\\Delta(X)\le\eps}}\dist_\nu(X,\cR),
 \qquad \nu\in\{m,F\}.
\]
We adapt the loss argument of \cite[Section 11]{zhou}. In this setting we need no list of all vertices of $K$. They can be defined by the sign inequalities, and a common proper face suffices in place of an edge.

\subsection{A uniform linear loss estimate}
Let $\cV$ be the vertex set of $K$ and put
\begin{equation}\label{eq:gap}
 \sigma^2=\min_{\substack{R,S\in\cV\\ R\ne S}}\|R-S\|_m^2,\quad
 \gamma=\min_{S\in\cV\setminus\cR}(C-\|S\|_m^2),\quad
 e_0=\min\left\{\frac{\sigma^2}{4M},\frac{\gamma}{2}\right\},
\end{equation}
using $\min\varnothing=+\infty$ for $\gamma$. Here $\sigma$ denotes a separation, independent of the coordinate signs that have already been removed.

\begin{lem}[Nearest maximizing vertex]\label{lem:nearest}
One has $\cR\subset\cV$ and $e_0>0$. If $\Delta(X)<e_0$, every convex representation of $X$ by vertices assigns weight greater than $1/2$ to the same $R\in\cR$. This $R$ is the unique nearest vertex of $\cR$ in both norms. For all $G(X)=1$,
\begin{equation}\label{eq:linear}
 \dist_m(X,\cR)\le L_0\Delta(X),\qquad L_0=\frac{2\sqrt C}{e_0}.
\end{equation}
\end{lem}

\begin{proof}
Write $X=\sum_{S\in\cV}\lambda_S S$, $\lambda_S\ge0$, $\sum_S\lambda_S=1$. The variance identity reads
\begin{align}
 \Delta(X)&=\sum_S\lambda_S(C-\|S\|_m^2)+\sum_S\lambda_S\|S-X\|_m^2\nonumber\\
 &=\sum_S\lambda_S(C-\|S\|_m^2)
   +\tfrac12\sum_{S,T}\lambda_S\lambda_T\|S-T\|_m^2 .\label{eq:var}
\end{align}
The sums are nonnegative by Proposition~\ref{prop:sharp}. At zero loss every vertex of positive weight equals $X$. This proves the first assertions by finiteness. Moreover,
\[
 \Delta(X)\ge\frac{\sigma^2}{2}\left(1-\sum_S\lambda_S^2\right)
             \ge\frac{\sigma^2}{2}(1-\max_S\lambda_S).
\]
Below $e_0$ some weight $\lambda_R$ exceeds $1/2$ and its vertex must be maximizing by the $\gamma$ term. Put $p'=1-\lambda_R$. If $p'>0$, \eqref{eq:var} and Cauchy--Schwarz give
\[
 \Delta(X)\ge(1-p')\sum_{S\ne R}\lambda_S\|S-R\|_m^2
 \ge\frac{1-p'}{p'}\|X-R\|_m^2 .
\]
Consequently $\|X-R\|_m^2\le\Delta(X)$ and $\|X-R\|_F^2\le M\Delta(X)<\sigma^2/4$. Distinct vertices are separated by at least $\sigma$ in both norms, proving uniqueness. Also
\[
 \|X-R\|_m\le2\sqrt C\,p'\le 4\sqrt C\,\Delta(X)/\sigma^2 .
\]
The claims are immediate for $p'=0$. For $\Delta(X)\ge e_0$ use the bound $2\sqrt C$ on the diameter. This proves \eqref{eq:linear}.
\end{proof}

\begin{rem}[A bound requiring no vertex enumeration]\label{rem:cramer}
One can replace $e_0$ everywhere by the following smaller positive number:
\begin{equation}\label{eq:floor}
 D_0=d_0!\,(2^k)^{d_0},\qquad
 \underline e=\frac{1}{4M^2(\prod_i m_i)D_0^4},\qquad d_0=k(n-k).
\end{equation}
Indeed, eliminate the last column of each block by centering. In \eqref{eq:G} select one maximizing label for each block and sign pattern. Taking all possible selections expresses $K$ by linear inequalities with right side $2^k$ and integer coefficients of absolute value at most $2^k$. For each sign and free coordinate, a choice contributes zero or a single signed unit, including the choice of the eliminated label. At a vertex one can select $d_0$ linearly independent active inequalities, since otherwise a small line segment through the point would be feasible. By Cramer's rule all entries of that vertex have a common denominator at most $D_0$. Two distinct vertices differ in some entry by at least $D_0^{-2}$. Thus $\sigma^2\ge 1/(M D_0^4)$. Since $(\prod_i m_i)C$ is an integer by \eqref{eq:C}, a nonzero vertex loss is at least $1/((\prod_i m_i)D_0^2)$. These bounds give $\underline e\le e_0$.
\end{rem}

\subsection{The exact tangent modulus}
If $d_0=1$, necessarily $(n,k)=(2,1)$, and both endpoints of $K$ maximize, so both moduli vanish. Otherwise define
\[
 \cE=\{(R,S):R\in\cR,\ S\in\cV\setminus\{R\},\ [R,S]\subset\partial K\}.
\]
The boundary is relative to $\cT$. Each vertex lies on a facet of positive dimension, so $\cE\ne\varnothing$. For such a pair put
\[
 b_{RS}=\|S-R\|_m^2,\qquad
 a_{RS}=2(C-\langle R,S\rangle_m)=C-\|S\|_m^2+b_{RS}.
\]

\begin{thm}[Exact distance at small tangent loss]\label{th:omega}
For $d_0\ge2$, $\nu\in\{m,F\}$ and $0\le\eps<e_0$,
\begin{equation}\label{eq:omega}
 \omega_\nu(\eps)=
 \max_{(R,S)\in\cE}
 \frac{2\eps\,\|S-R\|_\nu}
 {a_{RS}+\sqrt{a_{RS}^2-4b_{RS}\eps}}.
\end{equation}
In particular the optimal leading coefficient of $\eps$ is $\max_{\cE}\|S-R\|_\nu/a_{RS}$.
\end{thm}
\begin{proof}
It suffices to treat $\eps>0$. On the first half of $[R,S]$ the loss is
\[
 \Delta(R+u(S-R))=a_{RS}u-b_{RS}u^2.
\]
It increases strictly up to the midpoint since $a_{RS}\ge b_{RS}>0$, and its midpoint value is at least $\sigma^2/4$. Its first solution at loss $\eps$ is
\[
 u_S=\frac{2\eps}{a_{RS}+\sqrt{a_{RS}^2-4b_{RS}\eps}}<\tfrac12 .
\]
The point $X_S=R+u_S(S-R)$ is on the gauge sphere, and its nearest maximizing vertex in each norm is $R$ by Lemma~\ref{lem:nearest}. This proves attainability of each candidate.

Conversely, take $G(X)=1$ and $\Delta(X)\le\eps$. Choose a supporting facet through $X$ and express $X$ by its vertices. Its majority vertex $R$ is maximizing, and all other vertices in the representation form pairs in $\cE$ with $R$. If $X\ne R$, write
\[
 X=R+p'(U-R),\quad
 p'=\sum_{S\ne R}\lambda_S<1/2,\quad
 U=\sum_{S\ne R}(\lambda_S/p')S .
\]
Then $U\ne R$ by extremality. Put $s'=\sum_{S\ne R}\lambda_S/u_S$. If $s'>1$, the point $R+(X-R)/s'$ is a convex combination of the $X_S$ and has loss at least $\eps$ by concavity. However it has strictly smaller loss than $X$, by the same increasing quadratic on $[R,U]$ since $\|U\|_m^2\le C$. This is impossible. Hence $s'\le1$ and $X$ is a convex combination of $R$ and the $X_S$. The triangle inequality gives the upper bound in either norm. Finally take the limit in the finite maximum.
\end{proof}

\section{The exact profile at positive distance}\label{sec:profile}
We now make the neighborhood in Theorem~\ref{th:local} explicit. Use \eqref{eq:polyconstants}, \eqref{eq:linear} and, if desired, \eqref{eq:floor}. Put
\begin{equation}\label{eq:radius}
 \begin{aligned}
 L_1&=2BM\sqrt C\,L_0,\\
 \tau&=\min\left\{\tau_0,\frac1{\sqrt{2C}},
                  \frac1{8CL_0},\frac1{8CL_1}\right\},\qquad
 r_{\cA}=\min\left\{\frac1{2M},\frac{\tau}{\sqrt{kM}}\right\}.
 \end{aligned}
\end{equation}
The radius is only a sufficient bound. Its main purpose is to make uniformity over perturbation directions explicit.

\begin{lem}[Control of the higher minors]\label{lem:wedge}
Let $G(X)=1$, $\Delta=\Delta(X)$ and $W_X=D^{-1/2}X$. Then
\begin{equation}\label{eq:wedge}
 J_2(X)\le 2M\sqrt C\,L_0\Delta,\qquad
 J_2(W_X)\le 2\sqrt C\,L_0\Delta.
\end{equation}
\end{lem}
\begin{proof}
For matrices $U,V$ of the same size, the triangle inequality and expansion of each exterior product of two columns give
\[
 |J_2(U)-J_2(V)|\le(\|U\|_F+\|V\|_F)\|U-V\|_F .
\]
Indeed, $u_i\wedge u_j-v_i\wedge v_j=(u_i-v_i)\wedge u_j+v_i\wedge(u_j-v_j)$, and summing the squares of the product bounds over $i<j$ is dominated by summing over all ordered pairs for each of the two terms separately. Use a nearest $R\in\cR$ in the weighted norm. Both $R$ and $D^{-1/2}R$ have rank one, and the corresponding pairs have Frobenius norms at most $\sqrt{MC}$ and $\sqrt C$, respectively. Apply \eqref{eq:linear} and $\|X-R\|_F\le\sqrt M\|X-R\|_m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:local}]
Let $r=d(H,H_0)\in(0,r_{\cA})$. By Lemma~\ref{lem:chart} we can write $H=H(Z)$. Set $h=r/\sqrt2$, $t=G(Z)>0$, $X=Z/t$ and $\Delta=C-\|X\|_m^2$. Equations~\eqref{eq:normcomp} and \eqref{eq:tg} show that
\begin{equation}\label{eq:tcontrol}
 t\le\sqrt{kM}\frac{h}{\sqrt{1-h^2}}\le\sqrt{kM}\,r\le\tau .
\end{equation}
By Lemmas~\ref{lem:minor} and~\ref{lem:wedge},
\begin{equation}\label{eq:hull}
 L(tX)\ge1+t-L_1 t^2\Delta .
\end{equation}

\head{The denominator}
Let $x_1,\ldots,x_k\ge0$ be the eigenvalues of $t^2 S_X$. Write
\[
 T=\sum_i x_i=t^2(C-\Delta),\qquad F=\prod_i(1+x_i),\qquad
 h^2=\sum_i\frac{x_i}{1+x_i}.
\]
Then $h^2\le T\le1/2$. If $e_j(x)$ denotes the $j$th elementary symmetric function, expansion gives
\begin{equation}\label{eq:detdrop}
 F(1-h^2)=\prod_i(1+x_i)-\sum_i x_i\prod_{\ell\ne i}(1+x_\ell)
        =1-\sum_{j=2}^k(j-1)e_j(x)\le1 .
\end{equation}
In particular $1/\sqrt F\ge\sqrt{1-h^2}$. This one-sided estimate retains the exact correction on rank-one directions.

\head{The distance parameter}
The contribution of more than one nonzero eigenvalue is controlled by
\[
 0\le h^2(1+T)-T
 =\sum_{i\ne j}\frac{x_i x_j}{1+x_i}\le 2e_2(x).
\]
With the empty sum interpreted as zero, Cauchy--Binet gives $e_2(x)=t^4J_2(W_X)^2$ by summing the two-row principal minors of $t^2W_X W_X^\top$. Consequently
\begin{align}
 \frac{h^2}{1-h^2}
 &\le T+4e_2(x)
 \le t^2(C-\Delta)+16C L_0^2 t^4\Delta^2
 \le t^2(C-\Delta/2).\label{eq:ratio}
\end{align}
For the last inequality use $\Delta\le C$ and $t\le1/(8CL_0)$. Concavity of the square root now gives
\begin{equation}\label{eq:linloss}
 \frac{h}{\sqrt{C(1-h^2)}}\le t\left(1-\frac{\Delta}{4C}\right).
\end{equation}

\head{A strict comparison off the sharp rays}
By \eqref{eq:log}, \eqref{eq:hull}, \eqref{eq:detdrop} and \eqref{eq:linloss},
\begin{align}
 \frac{V(H)}{V_0}-\Phi_C(r)
 &\ge\sqrt{1-h^2}\,t\Delta\left(\frac{1}{4C}-L_1t\right)\nonumber\\
 &\ge\frac{\sqrt{1-h^2}\,t\Delta}{8C}
 \ \ge\ \frac{r}{16 C^{3/2} L_0}\dist_m(X,\cR).
 \label{eq:rigid}
\end{align}
Here we used $t\le1/(8CL_1)$, $h\le t\sqrt C$, $\sqrt{1-h^2}\ge1/\sqrt2$ and \eqref{eq:linear}. Equality in the profile therefore requires $X\in\cR$.

\head{Attainment at each radius}
Conversely, take $R\in\cR$. For $0\le t\le\tau$, rank one and Lemma~\ref{lem:minor} give the exact formulas
\begin{equation}\label{eq:exactray}
 \frac{V(H(tR))}{V_0}=\frac{1+t}{\sqrt{1+Ct^2}},\qquad
 d(H(tR),H_0)^2=\frac{2Ct^2}{1+Ct^2}.
\end{equation}
For $r<r_{\cA}$, the parameter in \eqref{eq:parameter} satisfies $t\le r/\sqrt C\le\tau$, since $C\ge1$ and $r\le1$. Substitution proves \eqref{eq:profile}, including $r=0$. The profile is greater than one for small positive $r$, yielding strict local minimality.

\head{The limiting directions}
By \eqref{eq:exp}, uniformly on $G(X)=1$,
\[
 \frac{d(H(tX),H_0)^2}{2\eta_0(H(tX))^2}=\|X\|_m^2+O_{\cA}(t).
\]
The continuous loss vanishes precisely on $\cR$ in the compact sphere. This proves both implications of \eqref{eq:rays}. The upper bound for the limiting ratio follows from \eqref{eq:sharp}, and \eqref{eq:exactray} attains it in the limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:balanced}]
For balanced partitions \eqref{eq:C} gives \eqref{eq:Cstar}. In the case $q=1$ there are $2k-n$ singletons. If exactly one is present, the two largest weights are $1$ and $1/2$. With two or more, both are $1$. For $b=0$ and $q=2$ both are $1/2$.

Distinct balanced projectors are separated by at least $1/M$ in Frobenius norm. Indeed, on a block the entries are $\sigma_a\sigma_c/m_i$, and they vanish between blocks. Different supports give an entry differing by at least $1/M$. Identical supports recover the same unordered partition, so differing signs in an entry give a difference of at least $2/M$. Thus for $d_*(H)<1/(2M)$ the nearest plane is unique. All balanced planes are equivalent under signed permutations, so we may take $r_{n,k}=r_{\cA}$ for any balanced partition. Every plane on a sphere of smaller radius about one minimizing plane has that plane as its unique nearest minimizer. Apply Theorem~\ref{th:local}.

Finally $V$ is continuous on the compact Grassmannian, as is seen in local orthonormal frames by continuity of finite hulls and their volumes. By Theorem~\ref{th:minimum} every sequence with $\eta(H)\to0$ has $d_*(H)\to0$. The inequality $\eta(H)\ge\log\Phi_{C_*}(d_*(H))$ in this range and
\[
 \log\Phi_{C_*}(r)=\frac{r}{\sqrt{2C_*}}-\frac{1+C_*^{-1}}4 r^2+O(r^3)
\]
give the upper bound in \eqref{eq:balancedlim}. The attaining family \eqref{eq:parameter} gives the reverse bound.
\end{proof}

\section{Examples and comparison with earlier results}\label{sec:examples}
\subsection{Two singleton blocks in codimension two}
For $n=6$, $k=4$, a balanced representative is
\[
 Y_0=[e_1,e_1,e_2,e_2,e_3,e_4],\qquad V_*=\tfrac13 .
\]
Add $t(e_3+e_4)$ to the first column and subtract it from the second. In this direction $G(R)=\E|\eps_3+\eps_4|=1$ and $\|R\|_m^2=4$. Equation~\eqref{eq:main} becomes
\[
 \min_{d_*(H)=r} V(H)=\frac13\left(\sqrt{1-r^2/2}+\frac r{\sqrt8}\right)
\]
for small $r$. The perturbation is entirely transverse to the first axis. Replacing $e_3+e_4$ by $e_1+e_3$ preserves $G(R)=1$ but gives $\|R\|_m^2=3$.

For comparison, a simplex projection with $k$ blocks has dimension $k-1$. With the same block sizes its sharp squared projector speed divided by two is $(M-1)(1+M/s)$ by \cite[Theorems 10.2 and 10.3]{zhou}. For $k\ge2$ this agrees with \eqref{eq:C} unless $M=2$ and at least two blocks are singletons. Even when the values agree, the list of sharp directions can differ, since the pair in case (ii) need not contain the source index.

\subsection{Lines}
Let $H=\R a$ with $\|a\|_2=1$ and $a_i\ge0$ after coordinate sign changes. Choose $u=\one/\sqrt n$. Then $\langle a,u\rangle=\alpha$ is maximal among the signed diagonal unit vectors up to absolute value. Thus $r=d_*(H)=\sqrt{2(1-\alpha^2)}$. For $\alpha<1$ write $a=\alpha u+\sqrt{1-\alpha^2}\,v$ with $v\perp u$, $\|v\|_2=1$. The one-block estimate of Proposition~\ref{prop:sharp} gives $\max_i v_i\ge1/\sqrt{n(n-1)}$. Hence
\[
 \frac{V(H)}{V_*}=\sqrt n\max_i a_i\ge\alpha+\frac{\sqrt{1-\alpha^2}}{\sqrt{n-1}}.
\]
Take $v=(1,\ldots,1,-(n-1))/\sqrt{n(n-1)}$. The resulting $a$ is nonnegative exactly when $r\le\sqrt{2/n}$. Thus the same profile is sharp on this explicit interval, including the endpoint.

\subsection{An exact tangent modulus in two variables}
For sizes $(2,1)$ the two nonzero columns are $u,-u$ with $u=(x,y)$. Here
\[
 G=\tfrac12(|x+y|+|x-y|)=\max\{|x|,|y|\},\qquad
 \|X\|_m^2=x^2+2y^2 .
\]
The gauge ball is a square, all four vertices maximize, and $e_0=1/2$ in \eqref{eq:gap}. On a horizontal side the distance in the weighted norm to the nearest vertex at loss $\eps$ is $1-\sqrt{1-\eps}$. On a vertical side it is $\sqrt2(1-\sqrt{1-\eps/2})$. Rationalizing shows the horizontal value is larger for $0<\eps<1/2$. In the ordinary Frobenius norm the distance is $\sqrt2$ times the change of the varying coordinate on either side. Thus \eqref{eq:omega} gives
\[
 \omega_m(\eps)=1-\sqrt{1-\eps},\qquad
 \omega_F(\eps)=\sqrt2\bigl(1-\sqrt{1-\eps}\bigr).
\]

\subsection{Hyperplanes}
There is a direct overlap with the sharp four-coordinate profile of Fang and Wang \cite[Theorem 1]{fw}. For $k=n-1$, $n\ge4$, let $H=a^\perp$ with $a$ a unit normal. By symmetry take $a_1\ge\cdots\ge a_n\ge0$. Set $a_*=(e_1+e_2)/\sqrt2$, $\tau=\|a-a_*\|_2$ and $\alpha=\langle a,a_*\rangle$. The nearest minimizing normal is $a_*$ up to ties, since the absolute inner product with a signed two-coordinate normal is at most $(a_1+a_2)/\sqrt2$. Cauchy's projection formula \cite[Section 3.3]{nt} and the distance between normal lines give
\[
 \frac{V(H)}{V_*}=\sqrt2\,\E|\langle a,\eps\rangle|,\qquad
 \alpha=1-\frac{\tau^2}{2},\quad r=d_*(H)=\sqrt{2(1-\alpha^2)} .
\]
Here the signs in the expectation have length $n$. For $0\le\tau\le\sqrt{2-\sqrt2}$, the sharp bound of \cite{fw} becomes
\[
 \sqrt2\,\E|\langle a,\eps\rangle|
 \ \ge\ 1-\frac{\tau^2}{2}+\frac{\tau}{2}\sqrt{1-\frac{\tau^2}{4}}
 \ =\ \sqrt{1-r^2/2}+\frac{r}{\sqrt8}.
\]
Equality holds for $a=(\alpha,\alpha,\sqrt{1-\alpha^2},\sqrt{1-\alpha^2},0,\ldots,0)/\sqrt2$. Thus the hyperplane case in these dimensions was already known on the explicit interval $0\le r\le1$.

\paragraph{Use of generative AI.}
ChatGPT was used to develop and check mathematical arguments and to draft and revise the exposition.


\begin{thebibliography}{9}
\small
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{dds} A. De, I. Diakonikolas and R. A. Servedio. \emph{A robust Khintchine inequality, and algorithms for computing optimal constants in Fourier analysis and high-dimensional geometry}. \arx{1207.2229}. See also the \href{https://www.cs.columbia.edu/~rocco/Public/dds-khintchine-journal.pdf}{journal version}, Section 3.1.
\bibitem{fw} X. Fang and T. Wang. \emph{A two-regime Khintchine inequality and an improved bound on the degree-1 Fourier weight for linear threshold functions}. \arx{2608.27908}.
\bibitem{iv} G. Ivanov. \emph{On the volume of projections of the cross-polytope}. Discrete Math. \textbf{344} (2021), no.~5, 112312. \arx{1808.09165}.
\bibitem{ky} V. K. Ky. \emph{Maximal sections of the cube}. \arx{2611.30144}.
\bibitem{nt} P. Nayar and T. Tkocz. \emph{Extremal sections and projections of certain convex bodies. A survey}. \arx{2210.00885}.
\bibitem{mahler} OpenAI. \href{https://github.com/openai/math/blob/main/preprints/The-symmetric-Mahler-conjecture-and-its-equality-cases-September-22-2026/paper.pdf}{\emph{The symmetric Mahler conjecture and its equality cases}}. Preprint, 22 September 2026. See also the \href{https://github.com/openai/math/blob/main/lean/docs/087.md}{formalization scope}.
\bibitem{sz} S. J. Szarek. \emph{On the best constants in the Khinchin inequality}. Studia Math. \textbf{58} (1976), 197--208.
\bibitem{xie} X. Xie. \emph{Stability of Szarek's inequality with best constant}. \arx{2610.07526}.
\bibitem{zhou} Zhou Longfei. \emph{Minimum-volume projections of a regular simplex and sharp stability}. \arx{2612.37348v2}.
\end{thebibliography}
\end{document}